\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.05in,top=0.97in,bottom=0.98in,headsep=0.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,tikz}
\usepackage{epstopdf-base}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdfauthor={Josh Winters},
  pdftitle={Covering effective resistance by tripods at the quadratic bound},
  pdfsubject={Optimal covers of resistance matrices by three-point pseudometrics},
  pdfkeywords={effective resistance, spanning forests, tripods, cut metrics}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\one}{\mathbf 1}

\newcommand{\tr}{\mathsf T}
\allowdisplaybreaks[1]
\begin{document}
\title[Effective resistance and tripods]{Covering effective resistance by tripods\\
at the quadratic bound}
\author{Josh Winters}
\date{14 December 2026}
\begin{abstract}
Let $R$ be the effective resistance matrix of the terminals of a finite
connected network. Give a distance matrix $D$ the cost
$Z(D)=\max_p 2p^\tr Dp$ over probability vectors $p$. We prove that
the minimum total cost of tripods whose sum dominates $R$ entrywise
is $Z(R)$. Here a tripod is a pseudometric with at most three distinct
positions. An optimal cover can reproduce every entry of $R$ exactly
if and only if $Ry$ is constant for a maximizing distribution $y$,
including at terminals of zero mass. The proof pairs a spanning tree
with a two-component spanning forest. Transferring a single edge
expresses a signed cut expansion in terms of squared winding numbers.
A merging identity then reduces stars to tripods while preserving $y$.
\end{abstract}
\maketitle

\section{The covering problem}

Effective resistances are sums of cut metrics, by the two-forest
formula. Adding the costs of those cuts can be wasteful. For instance,
a triangle with conductances $2/3$ has all three resistances equal to
one. The three singleton cuts with weights $1/2$ cost $3/2$ in total,
although the matrix itself costs only $4/3$. We show that allowing
three positions per summand suffices to attain the quadratic lower
bound on every network, if entrywise domination is allowed.

On a finite nonempty set $V$ write $\one$ for the all-ones vector and
$X_S(i,j)=|\one_S(i)-\one_S(j)|$ for the cut of $S\subseteq V$.
A star on a partition $\pi$ with arm lengths $b_S\ge0$ has distance
matrix $\sum_{S\in\pi} b_S X_S$. A \emph{tripod} is a star with at most
three blocks. These are precisely the pseudometrics with at most
three distinct positions. Indeed half the triangle excess
$d_{ij}+d_{ik}-d_{jk}$ gives the arm at $i$ for three positions.
We allow zero arms, including the zero matrix.

For a symmetric nonnegative matrix $D$ with zero diagonal, set
\[
 Z(D)=\max_{p\ge0,\ \one^\tr p=1}2p^\tr Dp .
\]
We call $Dp$ the potential at $p$. A finite family of tripods
$M_a$ covers $D$ if $\sum_a M_a\ge D$ entrywise, and costs
$\sum_a Z(M_a)$. The cover is \emph{exact} if equality holds entrywise.
For any maximizing $y$,
\begin{equation}\label{eq:lower}
       \sum_a Z(M_a)\ \ge\ \sum_a 2y^\tr M_a y\ \ge\ Z(D).
\end{equation}

\begin{theorem}\label{thm:main}
Let $R$ be the effective resistance matrix of $n\ge1$ labeled terminals
of a finite connected undirected network with positive edge conductances.
Several labels may mark the same vertex. For any probability
vector $y$ maximizing $2y^\tr R y$, put
$\alpha_i=Z(R)/2-(Ry)_i$. Then $\alpha_i\ge0$, and there is a tripod
cover of total cost $Z(R)$ with
\[
              \sum_a (M_a)_{ij}=R_{ij}+\alpha_i+\alpha_j
              \qquad(i\ne j).
\]
Every cover of this cost satisfies $M_a y=Z(M_a)\one/2$ for all $a$.
An exact cover of this cost exists if and only if $\alpha=0$,
equivalently, if $Ry$ is constant. This criterion is independent
of the choice of maximizer. The entries of $y$ may vanish.
\end{theorem}

Throughout, we use the resistances themselves as distances.
To motivate this choice, for nonnegative weights $w_{ij}$ define
\[
 w\cdot D=\sum_{i<j}w_{ij}D_{ij},\qquad
 L_3(w)=\max\{w\cdot M:M\text{ a tripod},\ Z(M)\le1\}.
\]
A test with two equal point masses bounds each entry of a feasible
table by one, so this is a maximum over a compact set. This formulation
of the three-block bound for graph tensors follows from the three-site
calculation in \cite[Proposition~6.2]{Zhou} and the definition in
\cite[(2.6)--(2.7)]{Wang}. For clarity, on a partition with inter-block
weight sums $a\ge b\ge c$, padding with empty blocks if necessary, the
maximum is
\[
 \begin{cases}
 a+b,& c(a+b)\le ab,\\[2pt]
 (ab+ac+bc)^2/(4abc),&c(a+b)>ab.
 \end{cases}
\]
We use only the metric definition of $L_3$.

\begin{corollary}\label{cor:graph}
For every $w\ge0$ one has $w\cdot R\le Z(R)L_3(w)$.
In particular, the maximum of $w\cdot R$ over terminal resistance
matrices with $Z(R)\le1$, allowing repeated terminals, is $L_3(w)$.
\end{corollary}
\begin{proof}
Apply the definition of $L_3$ to each nonzero summand divided by its
cost, and use nonnegativity of $w$. Conversely each tripod is itself a
terminal resistance matrix. Contract its zero arms, take the other arm
lengths as resistances and use the tips as terminals.
\end{proof}

The graph carrying $w$ may be unrelated to the network. Thus any
resistance matrix of spectral wire prices satisfying Zhou's mass
inequality $Z(R)\le1$ obeys the three-block bound. The proof uses
no assumption about tensor rank. Wang, Cao, Li and Gao
\cite[Theorem~4]{Wang} obtain the same maximum for sums of at most
two tree metrics. Section~\ref{sec:examples} shows that the resistance
matrices of $K_{r,r}$, $r\ge3$, lie outside that class.

\subsection*{Related work and proof strategy}
For a network on its terminal set, $Z(R)$ is four times the maximum
variance studied in \cite[\S5]{Variance}. The vector of total mass one
with constant potential is the node resistance curvature vector
\cite{DL,RSW}. It may have negative entries. We extend certain
terminals by pendant edges so that the maximizing probability has
constant potential in the extended network. For the relation to
expected degrees in spanning trees see \cite[Eq.~(8)]{DL} and
\cite{Curvature}.

The two-forest formula \cite{KKW,RSW} gives an expansion of $R$ into
cuts. To attain \eqref{eq:lower} we need summands with a common
maximizer. We encode the imbalance of each cut in a signed vector.
Section~\ref{sec:wind} expresses this vector as a nonnegative
combination of partition vectors, separately for each conductance
monomial after clearing denominators. Squared cycle circulations occur
in Kenyon's small-monodromy limit \cite[Theorem~3]{Kenyon}. In our
identity the circulation is defined by the components of the
complementary forest. After cancelling opposite sides of cuts, each
partition supplies a star with constant potential. A final induction
merges pairs of blocks in these stars.

\section{Optimality and constant potential}\label{sec:normal}

For a probability vector $p$ write $p(S)=\sum_{i\in S}p_i$.
For a tripod on three blocks, with masses $p_i$ and arms $b_i$,
the objective is
\[
 4\sum_i b_i p_i(1-p_i)=\sum_i b_i-\sum_i b_i(1-2p_i)^2.
\]
When all arms are positive, Cauchy--Schwarz gives the cost
$\sum_i b_i-(\sum_i 1/b_i)^{-1}$. Equality holds when $1-2p_i$
is proportional to $1/b_i$, which gives nonnegative masses.
If some arm vanishes, the cost is $\sum_i b_i$, attained by putting
$1/2$ on each positive arm and allocating any remainder to zero arms.
In either case every maximizer makes $b_i(1-2p_i)$ independent of $i$.
Adding $\sum_j b_jp_j$ gives the potential on block $i$. For two
blocks the same constant-potential conclusion follows from the
balanced split, and for the zero table it is immediate.

Consequently equality in \eqref{eq:lower} forces every summand to have
constant potential at $y$. In particular, with $E=\sum_a M_a-R$,
\begin{equation}\label{eq:excess}
                  Ey=Z(R)\one/2-Ry=\alpha .
\end{equation}
Thus an exact optimal cover requires $\alpha=0$. Conversely, the
specific cover in Theorem~\ref{thm:main} is exact when $\alpha=0$.

At a maximizer $y$, differentiation towards each point mass gives
$(Ry)_i\le Z(R)/2$, with equality on the support by averaging.
The inequality off the support can be an equality. On a three-vertex
path with unit resistances, equal mass on the two ends gives constant
potential, including at the middle vertex.

For each $\alpha_i>0$, extend terminal $i$ by a pendant edge of
resistance $\alpha_i$ and move its label to the new tip. Use a separate
edge for each such label, even at repeated terminals. Series addition
gives the extended resistance matrix $R'$ with diagonal zero and
$R'_{ij}=R_{ij}+\alpha_i+\alpha_j$ for $i\ne j$. Since
$\alpha_i y_i=0$ for every $i$, summing over $j\ne i$ gives
$(R'y)_i=(Ry)_i+\alpha_i=Z(R)/2$.
It suffices to decompose $R'$ exactly into tripods of constant
potential at $y$.

From now on denote the extended matrix by $R$. Combine masses at
coincident terminals and pull the final decomposition back to the
original labels. Indeed each quadratic objective depends only on
the combined masses, and every probability on the quotient lifts.
Thus identification preserves the cost of the matrix and of each
pulled-back tripod. One distinct terminal is trivial. Eliminate each
unmarked vertex $v$ by adding conductance
$c_{iv}c_{jv}/\sum_k c_{kv}$ between each pair of distinct neighbors
$i,j$. Substituting the conductance-weighted mean voltage at $v$ in
the current equations gives this rule and proves preservation of
terminal resistances. Combine parallel conductances. We now work on
$n\ge2$ vertices, all marked, with $Ry$ constant.

\section{Signed cuts and spanning forests}

Use a real vector space with one generator $[S]$ for each nonempty
proper subset and only the relations $[S^c]=-[S]$.
These symbols distinguish the two sides of a cut, whereas
$X_S=X_{S^c}$. For a partition into at least two blocks write $[\pi]=\sum_{S\in\pi}[S]$.
Let $c(F)$ denote the product of edge conductances and
$\tau=\sum_T c(T)$ over spanning trees. For an unordered split define
\[
 W_S=\frac1\tau\sum_{F:\,S\mid S^c}c(F),\qquad
 U=\sum_{S\mid S^c}W_S(1-2y(S))[S].
\]
The first sum ranges over spanning forests with exactly the
indicated two components. The second uses each split once. Its
summands do not depend on which side is chosen.

\begin{lemma}\label{lem:forest}
For a probability vector $y$ with $Ry$ constant one has
\begin{equation}\label{eq:trees}
 R=\sum_{S\mid S^c} W_S X_S,\qquad
 2\tau y_i=\sum_T c(T)(2-\deg_T i).
\end{equation}
\end{lemma}
\begin{proof}
Ground one vertex of the Laplacian $L$. Its reduced determinant
is $\tau$ by the matrix-tree theorem. Adding a test edge of
conductance $t$ between $i$ and $j$ changes that determinant to
$\tau(1+tR_{ij})$ by the rank-one determinant identity, since the
quadratic form of the grounded inverse on a unit source and sink
is the voltage drop. In the tree expansion its linear coefficient
counts precisely the two-forests separating $i$ and $j$. This proves
the first formula and shows that the weighted spanning tree inclusion
probability of an edge $ij$ is $c_{ij}R_{ij}$.

For any zero-sum vector $b$, the voltage for current $b$ is $-Rb/2$
up to a constant. Indeed write the grounded inverse, padded with
zeros, as $K$. Then $R_{ij}=K_{ii}+K_{jj}-2K_{ij}$ by the unit
current formula. It follows that $LR$ acts by $-2$ on zero-sum
vectors. Since $LRy=0$ and $\one^\tr y=1$,
$LR=-2(I-y\one^\tr)$. Taking diagonal entries gives
$\sum_j c_{ij}R_{ij}=2(1-y_i)$. The left side is the expected
degree in the weighted spanning tree.
\end{proof}

In particular the signed imbalance can be expanded without treating
$y$ as an independent variable. Substitution in $\tau^2 U$ gives
\[
       \tau^2 U=\sum_{T,F} c(T)c(F)
       \left(1+\sum_{i\in S}(\deg_T i-2)\right)[S],
\]
where $F$ is a spanning two-forest and $S$ is one of its components.
Here $T$ and $F$ may share edges. For a fixed loopless
multigraph $H$ on the $n$ vertices with $2n-3$ labeled edge copies
define
\begin{equation}\label{eq:V}
 V(H)=\sum_{T,F}m_T(S)[S],\qquad
 m_T(S)=1+\sum_{i\in S}(\deg_T i-2),
\end{equation}
where $T,F$ divide the edge copies into a spanning tree and a
spanning two-forest, and $S$ is either component of $F$.
The two choices give the same term because the two $m_T$ values sum
to zero. For the monomial $\prod_e c_e^{r_e}$ in $\tau^2U$, form $H$
with $r_e$ labeled copies of each edge $e$. Its coefficient is
$V(H)/\prod_e r_e!$. Indeed a doubled edge must occur once in
each forest, giving two labelings. Higher multiplicities give zero.

\section{A squared winding identity}\label{sec:wind}

Suppose $n\ge3$. Divide the same labeled edge copies in a second
way, into a spanning three-forest $G$ with components $A,B,C$ and a
connected spanning graph $J$ with a unique cycle. Orient that cycle.
Let $\omega$ count steps from $A$ to $B$ minus steps back.
Conservation gives the same net count for $B$ to $C$ and for $C$
to $A$. Only the sign can depend on the ordering or orientation.

\begin{theorem}\label{thm:wind}
For every such $H$,
\begin{equation}\label{eq:wind}
 V(H)=\sum_{G,J}\omega^2\big([A]+[B]+[C]\big).
\end{equation}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.12,every node/.style={font=\small}]
\foreach \i in {0,...,5}{\coordinate (x\i) at ({90-60*\i}:1.14);}
\foreach \i/\j in {0/3,1/4,2/5}
  \draw[very thick,orange!80!black,dashed] (x\i)--(x\j);
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/0}
  \draw[->,>=stealth,thick,blue!65!black,shorten <=8pt,shorten >=8pt] (x\i)--(x\j);
\foreach \i/\a in {0/A,1/B,2/C,3/A,4/B,5/C}
  \node[draw,circle,fill=white,inner sep=2pt] at (x\i) {$\a$};
\node[align=left,text width=7cm] at (5.6,0) {The dashed edges form $G$.\\
The cycle $J$ visits $A,B,C$ twice in order.\\
Its term in \eqref{eq:wind} is $4([A]+[B]+[C])$.};
\end{tikzpicture}
\caption{A division with winding number two. The crossing in the middle
is not a vertex.}
\end{figure}

\begin{proof}
Fix $T,F$. Denote the components of $F$ by $P,Q$ and the numbers
of components of the induced forests $T[P],T[Q]$ by $k_P,k_Q$.
Counting the $k_P+k_Q-1$ tree edges between the parts gives
$m_T(Q)=k_P-k_Q$. Thus the term in \eqref{eq:V} is
\begin{equation}\label{eq:parts}
                   (k_P-1)[Q]+(k_Q-1)[P].
\end{equation}

For each edge $e$ of $F[P]$ choose a direction $x\to y$.
Deleting $e$ from $F[P]$ splits $P$ into $A_e,B_e$ containing
$x,y$ respectively. Add $e$ to $T$ and direct the resulting cycle
in the direction of $e$. Let $w_e$ be the net count from $A_e$
to $B_e$ around this cycle. Reversing the choice swaps the labels
and reverses the cycle, preserving $w_e$. We claim
\begin{equation}\label{eq:transfer}
                     \sum_{e\in F[P]}w_e=k_P-1.
\end{equation}

Orient each $f\in T[P]$ arbitrarily. For a tree $K$ let
$\chi^K_g(a,b)$ be $1$, $-1$ or $0$ according as the path from $a$
to $b$ traverses the oriented edge $g$ forwards, backwards or
not at all. Write $e=x_e\to y_e$ and $f=u_f\to v_f$. The marked
cycle takes $e$ forwards and then follows the $T$ path back. Hence
\[
 w_e=1-\sum_{f\in T[P]}
       \chi^T_f(x_e,y_e)\,\chi^{F[P]}_e(u_f,v_f).
\]
Indeed only edges of $T[P]$ can cross directly between $A_e$ and
$B_e$. The second factor is the signed crossing of this split by
$f$ in its chosen direction.

For fixed $f$, let $h_f$ be the indicator of the component of
$T-f$ containing $v_f$. Then $\chi^T_f(a,b)=h_f(b)-h_f(a)$.
Telescoping along the $F[P]$ path from $u_f$ to $v_f$ gives
\[
 \sum_{e\in F[P]}\chi^{F[P]}_e(u_f,v_f)
       \big(h_f(y_e)-h_f(x_e)\big)=h_f(v_f)-h_f(u_f)=1 .
\]
Summing the formula for $w_e$ therefore gives
$(|P|-1)-(|P|-k_P)=k_P-1$, proving \eqref{eq:transfer}.

Use \eqref{eq:transfer} in both parts of \eqref{eq:parts}. For each
marked $e$ the new division is $G=F-e$, $J=T+e$. Conversely, for
fixed $G,J$ every cycle edge joining two distinct components of $G$
gives exactly one marked division by setting $T=J-e$, $F=G+e$.
Fix the orientation of the cycle of $J$. A step from $A$ to $B$
now contributes $\omega[C]$, and a step back contributes
$-\omega[C]$. The sign follows from the convention that the marked
edge ran forward in \eqref{eq:transfer}. Together these steps
contribute $\omega^2[C]$. The other pairs contribute
$\omega^2[A]$ and $\omega^2[B]$. This proves \eqref{eq:wind}.
Parallel edges forming a cycle of length two give zero net count.
\end{proof}

\section{Combining the cuts}

By Theorem~\ref{thm:wind} and the coefficient formula for $\tau^2 U$,
$U$ is a nonnegative combination of three-block partition vectors.
For two vertices the same holds since $U=0$.
We now arrange that no split occurs in both orientations.
Keep a single coefficient for each partition, initially zero
outside the given combination. Fix $S\mid S^c$. If partitions
$\pi,\rho$ of positive coefficient contain $S,S^c$ respectively,
subtract the smaller coefficient from both and add it to that of
\[
    (\pi\setminus\{S\})\cup(\rho\setminus\{S^c\}).
\]
This is a partition with at least four blocks, since each original
partition has at least three. The signed vector is unchanged by
$[S]+[S^c]=0$. The total coefficient of every other block is
unchanged as well. The new partition contains neither $S$ nor $S^c$,
so the number of positive coefficients on partitions containing
either side strictly decreases. Thus this split is resolved in
finitely many steps. Later operations cannot restore a vanished
block. Processing the finitely many splits in turn proves the claim.

Write $z_S=1-2y(S)$. Only blocks with $z_S>0$ can now occur, and
each such block occurs with total coefficient $W_S z_S$. This follows
by comparing coefficients in the signed space, where distinct
unordered splits are independent. If $\lambda_\pi$ are the remaining
partition coefficients, the extended distance matrix therefore equals
\begin{equation}\label{eq:stars}
 R=\sum_{S\mid S^c:\,z_S=0}W_S X_S+
       \sum_\pi\lambda_\pi\sum_{S\in\pi}\frac{X_S}{z_S}.
\end{equation}
The first terms are balanced cuts. In the star inside the second
sum, the potential at a site in block $B$ is
$\sum_{S\in\pi} y(S)/z_S+(1-2y(B))/z_B$, independent of $B$.

\begin{lemma}\label{lem:reduce}
For a partition into $k\ge3$ blocks of masses less than $1/2$,
the star $D=\sum_i X_i/u_i$ with $u_i=1-2y_i$ is a nonnegative
sum of tripods with constant potential at $y$. Here $y_i$ denotes
the mass of block $i$ and $X_i$ its cut.
\end{lemma}
\begin{proof}
The block masses sum to one, so $\sum_i u_i=k-2$.
Use induction, starting with $k=3$. Suppose $k\ge4$. For $i<j$
put $v_{ij}=u_i+u_j-1=1-2(y_i+y_j)$. If this is nonnegative set
\[
 D^{ij}=X_{i\cup j}+\sum_{r\notin\{i,j\}}\frac{v_{ij}}{u_r}X_r .
\]
For positive $v_{ij}$ this is $v_{ij}$ times the star after
merging the two blocks. For zero it is a balanced cut.

Choose real numbers $a_i$ such that $\beta_{ij}=a_i+a_j$
is nonnegative, vanishes on pairs with $v_{ij}<0$, and
$B=\sum_ia_i u_i>0$. To see existence, the pairs of mass
greater than $1/2$ intersect one another. We use the same observation
as in Step~1 of the proof of \cite[Theorem~4]{Wang}. If some index is in none
of those pairs, take its coefficient equal to one and all others zero.
Otherwise they have a common index. Indeed if two intersect at
one index and a third avoids it, the three form a triangle and every
pair meeting all three lies in that triangle. This would leave an
unused index. Give the common index $-1/2$ and all others $1/2$.
Then $B=(k-2)/2-u_{\rm common}>0$ since the common index has
positive mass and $k\ge4$.

Both choices satisfy the identity
\begin{equation}\label{eq:merge}
           \sum_{i<j:\,v_{ij}\ge0}\beta_{ij}D^{ij}=(k-3)B D .
\end{equation}
To verify it put $A=\sum_ia_i$,
$W=\sum_{i<j}\beta_{ij}v_{ij}$,
$W_i=\sum_{j\ne i}\beta_{ij}v_{ij}$ and
$d_i=\sum_{j\ne i}\beta_{ij}$. Direct summation gives
\[
 d_i=(k-2)a_i+A,\quad W=(k-2)B-A,\quad
 W_i=((k-4)a_i+A)u_i+B-A .
\]
On the pair of blocks $i,j$, the merged-block cuts contribute
$d_i+d_j-2\beta_{ij}$. The other cuts contribute
$(W-W_i)/u_i+(W-W_j)/u_j$. Adding, the part associated to $i$ is
$d_i-2a_i+(W-W_i)/u_i=(k-3)B/u_i$, and likewise for $j$.
This proves \eqref{eq:merge}. Divide by $(k-3)B$ and apply the
induction hypothesis to the smaller stars.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:reduce} to \eqref{eq:stars}. The balanced cuts and
the resulting tripods all have constant potential at $y$. For any star
$M$ and any $v$ with $\one^\tr v=0$, we have $v^\tr M v\le0$ because
$v^\tr X_S v=-2v(S)^2$. Hence $My$ constant implies $y$ is maximizing,
by expanding around $y$. Returning to the notation of
Section~\ref{sec:normal}, the cover of the original network has sum
$R'$ and cost $2y^\tr R'y=Z(R)$. The equality assertions follow from
\eqref{eq:excess} and the formula for $R'$.
\end{proof}

\section{Size, exactness and examples}\label{sec:examples}

\subsection*{Number of tripods}
For $Z(R)>0$, the particular sum in Theorem~\ref{thm:main} can be
realized with at most
\[
             \binom n2-n+1+\one_{\{|\operatorname{supp} y|=2\}}
\]
tripods. Indeed, discard zero terms and divide each tripod by its
cost. This gives a convex combination for $R'/Z(R)$ inside
$\{M:My=\one/2\}$ in the $\binom n2$-dimensional space of symmetric
matrices with zero diagonal. The map $M\mapsto My$ has rank $n$ if
at least three coordinates of $y$ are positive, and $n-1$ if exactly
two are positive. To see this, a vector $z$ annihilating the range
must satisfy $z_i y_j+z_j y_i=0$ on every pair. It vanishes off the
support, and the ratios $z_i/y_i$ on the support are pairwise
opposites. Support of size one is impossible at positive cost.
Carath\'eodory's theorem in this affine space now gives the bound.

\subsection*{Zero masses and alternative covers}
By \eqref{eq:excess}, if $\alpha=0$ all optimal covers are exact on
pairs with at least one endpoint of positive mass. There can still be
slack on other pairs. For the unit path $0,1,2,3$, equal mass on the
ends gives constant potential $3/2$, and the three unit cuts show
$Z(R)=3$. Instead, put $0$ and $3$ on opposite sides of a cut of length
three. Place $i=1,2$ independently on the side of $3$ with probability
$i/3$. The four cuts weighted by their probabilities still cost three.
They reproduce all entries except $R_{12}=1$, which increases to $5/3$.

In contrast, consider a star with three unit arms and include its
center as a fourth terminal. Uniform mass on the leaves gives potential
$4/3$ at the leaves and $1$ at the center, so maximizes by the
zero-sum calculation above. No exact cover of cost $8/3$ exists.
The pendant extension in the theorem raises the center-to-leaf
distances to $4/3$.

\subsection*{A family beyond sums of two trees}
For $r\ge3$ take all vertices of $K_{r,r}$ as terminals and give each
edge conductance one. For distinct vertices the resistance is $2/r$
within a part and $(2r-1)/r^2$ across parts. For the first formula,
voltages $1/r,-1/r$ at the two terminals and zero elsewhere give a
unit source and sink. For the second, symmetry and the tree inclusion
probability in Lemma~\ref{lem:forest} give the number of edges of a
tree divided by $r^2$. See also \cite[Theorem~2.3]{DY}. Uniform mass
has constant potential, so the cover can be exact.

To show these matrices are outside the hypothesis of
\cite[Theorem~4]{Wang}, fix distinct $i,j$ in the first part and
distinct $k,l$ in the second. Compare the three pairing sums
\[
 R_{ij}+R_{kl},\qquad R_{ik}+R_{jl},\qquad R_{il}+R_{jk}.
\]
The first exceeds each of the other two by $2/r^2$. For a tree
pseudometric, the two largest sums are equal. Indeed, singleton cuts
add equally to all sums, and all edges splitting the quartet two
against two induce the same split. In a sum of two trees, for the
first pairing to beat both others, one tree must depress the second
pairing and the other must depress the third. Each depression must
therefore be exactly $2/r^2$. For either tree $t$ this would give
\[
             |(t_{ik}-t_{jk})-(t_{il}-t_{jl})|=2/r^2 .
\]
The $r$ real numbers $t_{ik}-t_{jk}$ cannot be pairwise at this
positive distance when $r\ge3$.

\section*{Research process}
AI agents developed the argument, carried out the computational
checks, and drafted and revised the manuscript. The star reduction
adapts an earlier unpublished argument for tree metrics from the
same project. The proofs are independent of the computations.
No independent human review is claimed.

\end{document}